\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{booktabs}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{definition}[theorem]{Definition}

\title{Point Density Measures: A Measure-Theoretic Framework with Applications to Geometric Probability}
\author{Rajesh Dachiraju\\Hyderabad, India\\rajesh.dachiraju@gmail.com}
\begin{document}

\maketitle
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
% Title
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

%\title{Point Density Measures: A Measure-Theoretic Framework with Applications to Geometric Probability}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
% Abstract
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\begin{abstract}

The notion of point density is widely used in geometry, probability,
sampling theory, computational science, and spatial statistics to
describe the distribution of discrete point sets. Although commonly
interpreted as the number of points per unit volume, the concept is often
used without a unified measure-theoretic formulation, leading to
ambiguities between counting measures, empirical measures, sampling
measures, intensity measures, and density functions. This paper develops
a unified measure-theoretic framework centered on the concept of a
\emph{point density measure}, regarded as the intrinsic mathematical
object describing the spatial distribution of point density over a
measurable space. Counting measures and empirical measures are considered
as fundamental constructions associated with discrete point sets, while
point density functions arise only when the corresponding point density
measure is absolutely continuous with respect to a prescribed reference
measure, in which case they are obtained through the Radon--Nikodym
theorem. The framework clarifies the relationships among these
measure-theoretic objects and provides a consistent mathematical language
for deterministic point configurations and probabilistic sampling
procedures. As an application, Bertrand's paradox is reinterpreted within
this framework by viewing the classical sampling procedures as inducing
different point density measures on a common measurable parameter space.
The resulting probability measures are obtained by normalization of the
corresponding point density measures, illustrating that the differing
probabilities arise from different choices of underlying measures rather
than from an inconsistency in probability theory. The proposed framework
provides a unified perspective on point distributions with potential
applications in geometric probability, stochastic geometry, spatial
statistics, computational geometry, sampling theory, image analysis, and
point cloud processing.

\end{abstract}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%\keywords{
%point density,
%counting measure,
%empirical measure,
%sampling measure,
%Radon--Nikodym theorem,
%geometric probability,
%Bertrand paradox,
%measure theory
%}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%\subjclass[2020]{
%28A25,
%28A33,
%60D05,
%60G55,
%52A22
%}
%
%
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Introduction}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

The concept of density is fundamental throughout mathematics, physics,
engineering, and probability theory. Mass density, charge density,
probability density, and energy density describe the distribution of
physical or mathematical quantities relative to an underlying reference
measure. Within modern measure theory, these quantities are naturally
represented by measures, while density functions arise only when the
corresponding measures are absolutely continuous with respect to a chosen
reference measure. The Radon--Nikodym theorem provides the mathematical
foundation for this representation by establishing the existence of a
density function whenever absolute continuity holds
\cite{Halmos1974,Folland1999,Bogachev2007}.

Discrete point sets occur naturally in numerous branches of mathematics
and its applications. Examples include point clouds in computational
geometry, sampling locations in numerical analysis, particle systems in
statistical mechanics, spatial point patterns in stochastic geometry,
sensor networks, astronomical catalogues, and image feature
representations. The most immediate mathematical object associated with
such configurations is the counting measure, which records the number of
points contained in measurable subsets of the ambient space. While the
counting measure completely characterizes the point configuration, it does
not directly describe the spatial distribution of point concentration in a
form analogous to continuous densities.

The phrase ``point density'' is frequently used informally to denote the
number of points per unit volume or per unit area. However, this
interpretation depends upon the choice of reference measure and often
conflates several distinct mathematical objects, including counting
measures, empirical measures, sampling measures, intensity measures, and
their associated density functions. A unified measure-theoretic treatment
clarifies these distinctions by separating intrinsic measures from their
representations as density functions.

The principal objective of this paper is to formulate a unified framework
based on the notion of a \emph{point density measure}. The point density
measure is treated as the primary mathematical object describing the
spatial distribution of point density over a measurable space. Whenever
the point density measure is absolutely continuous with respect to a
prescribed reference measure, the associated \emph{point density
function} is obtained as its Radon--Nikodym derivative. This viewpoint is
consistent with the general philosophy of measure theory, where measures
are intrinsic objects and density functions are coordinate-dependent
representations.

Within this framework, we distinguish four related but mathematically
different objects: the counting measure associated with a discrete point
set, the empirical measure obtained from finite samples, the point density
measure describing spatial point distribution, and the point density
function representing the point density measure relative to a chosen
reference measure. Making these distinctions explicit provides a common
language for deterministic point configurations and probabilistic sampling
procedures.

An application of the framework is presented through Bertrand's paradox,
one of the classical problems in geometric probability. The paradox arises
from the ambiguity of the phrase ``choose a chord uniformly at random.''
Using point density measures, the different classical constructions are
interpreted as different measures defined on a common measurable parameter
space of geometric objects. The associated probability measures are then
obtained by normalization of the corresponding point density measures.
This interpretation places the classical constructions within a common
measure-theoretic framework and illustrates the role of the underlying
measure in determining probability.

The framework developed in this paper is applicable beyond Bertrand's
paradox. Potential applications include geometric probability, spatial
statistics, stochastic geometry, computational geometry, sampling theory,
image analysis, point cloud processing, and other areas in which the
distribution of discrete points plays a central role.

The paper is organized as follows. Section~2 introduces the motivation and
defines point density measures together with their fundamental
measure-theoretic properties. Section~3 discusses the construction of
point density measures from counting and empirical measures. Section~4
establishes the relationship between point density measures and probability
measures. Section~5 develops the framework for geometric probability.
Section~6 applies the theory to Bertrand's paradox. The final sections
contain a discussion of the framework and concluding remarks.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Literature Survey}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

The mathematical foundations of measure theory were established through
the work of Lebesgue, Radon, and Nikodym, providing a unified framework
for describing continuous and discrete distributions
\cite{Lebesgue1902,Radon1913,Nikodym1930,Halmos1974,Folland1999,Bogachev2007}.
The Radon--Nikodym theorem, in particular, forms one of the central
results of modern analysis by characterizing absolutely continuous
measures through measurable density functions relative to a prescribed
reference measure.

Measures associated with discrete point configurations have been studied
extensively in probability theory, stochastic geometry, and spatial
statistics. The counting measure provides the natural mathematical
representation of finite or countable point sets, while empirical measures
play a fundamental role in probability theory, statistics, and sampling
theory as normalized approximations of underlying probability
distributions
\cite{Billingsley1999,Dudley2002,Villani2009}.

Spatial point processes have been developed extensively in stochastic
geometry, where random point configurations are described through random
counting measures and their associated intensity measures
\cite{Daley2008,Daley2008b,Chiu2013,Last2017}.
Within this framework, the intensity function is interpreted as the
Radon--Nikodym derivative of the intensity measure whenever absolute
continuity with respect to the reference measure holds.
These concepts provide the standard mathematical language for describing
expected point distributions generated by stochastic sampling procedures.

Geometric measure theory has further extended the role of measures in the
study of geometric structures, including Hausdorff measures, rectifiable
sets, and fractal geometry
\cite{Federer1969,Mattila1995,EvansGariepy2015}.
These developments emphasize the viewpoint that measures constitute the
primary geometric objects, while densities are coordinate-dependent
representations whenever suitable reference measures exist.

The relationship between geometry and probability has also been studied
through geometric probability, integral geometry, and stochastic geometry
\cite{Santalo2004,KlainRota1997,Schneider2008}.
Among the classical problems in this area, Bertrand's paradox remains one
of the best-known examples illustrating that the phrase ``chosen at
random'' is mathematically incomplete unless an underlying probability
measure is specified. Numerous authors have analyzed the paradox using
different parameterizations, invariance principles, and probability
measures
\cite{Bertrand1889,Jaynes1973,Portnoy2015}.

Although these theories provide powerful mathematical tools for studying
continuous measures, counting measures, empirical measures, and spatial
point processes, the terminology surrounding ``point density'' is often
used informally across different disciplines.
In particular, counting measures, empirical measures, intensity measures,
sampling measures, and density functions are frequently discussed without
a unified measure-theoretic interpretation that clearly distinguishes
their respective mathematical roles.

The present paper adopts the viewpoint that the \emph{point density
measure} is the central object describing the spatial distribution of
point density. Counting measures and empirical measures are interpreted as
fundamental constructions associated with discrete point sets, while point
density functions arise only as Radon--Nikodym derivatives whenever
absolute continuity with respect to a reference measure holds. Within this
framework, probability measures associated with geometric sampling are
obtained by normalization of point density measures. This perspective
provides a unified measure-theoretic formulation connecting counting
measures, empirical measures, point density measures, and geometric
probability, with Bertrand's paradox serving as a representative
application.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Motivation}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

Measure theory provides a unified mathematical language for describing the
distribution of quantities over a measurable space. Classical examples
include mass measures in continuum mechanics, charge measures in
electromagnetism, probability measures in probability theory, and
Hausdorff measures in geometric measure theory. In each case, the measure
is regarded as the primary mathematical object, while any associated
density function is viewed as a representation of the measure with respect
to a chosen reference measure.

Discrete point sets arise naturally throughout mathematics and its
applications. Examples include point clouds in computational geometry,
sampling locations in numerical analysis, particle configurations in
statistical mechanics, sensor networks, astronomical catalogues, and
spatial point patterns in stochastic geometry. The most immediate
mathematical object associated with such collections is the counting
measure, which records the number of points contained in measurable
subsets of the underlying space.

Although counting measures provide an exact description of point
configurations, they do not directly quantify the spatial concentration of
points. In many applications one wishes to describe not merely the number
of points but their distribution relative to the geometry of the ambient
space. This naturally leads to the notion of a point density measure,
which assigns to each measurable region the amount of point density
contained within that region.

The terminology ``point density'' is often used informally to denote the
number of points per unit volume. However, from the viewpoint of measure
theory, the primary object should be the corresponding measure rather than
its coordinate representation. Only when the point density measure is
absolutely continuous with respect to a prescribed reference measure does
there exist a Radon--Nikodym derivative, referred to in this paper as the
\emph{Point Density Function}. Consequently, the Point Density Measure is
the intrinsic mathematical object, whereas the Point Density Function
depends upon the chosen reference measure.

This viewpoint parallels the standard treatment of probability theory.
Probability measures are fundamental, whereas probability density
functions exist only under appropriate regularity assumptions. Likewise,
the Point Density Measure provides an intrinsic description of the spatial
distribution of points, while the associated Point Density Function serves
as one possible representation whenever absolute continuity holds.

The objective of this paper is therefore to formulate Point Density
Measures within the framework of modern measure theory, to distinguish
them from counting measures and empirical measures, and to demonstrate how
they provide a natural language for geometric probability. As an
illustration of this framework, Bertrand's paradox is revisited by showing
that different sampling procedures correspond to different Point Density
Measures defined on a common measurable parameter space.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Point Density Measures}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

This section introduces the fundamental mathematical object studied in
this paper. For statements involving compact sets, assume that $\Omega$ is
locally compact and Hausdorff and that $\mathcal B=\mathcal B(\Omega)$
is its Borel $\sigma$-algebra. Measures called Radon below are Borel,
regular, and finite on compact sets. When the Radon--Nikodym theorem is
used, the measures in question are also assumed $\sigma$-finite. A
locally finite Radon measure on a $\sigma$-compact locally compact
Hausdorff space is $\sigma$-finite; otherwise $\sigma$-finiteness is
stated separately.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Point Density Measures}

The principal object of this paper is the Point Density Measure.

\begin{definition}[Point Density Measure]
Let $\Omega$ be a locally compact Hausdorff space and let
$\mathcal B=\mathcal B(\Omega)$. A \emph{Point Density Measure} is a
positive Radon measure

\[
\Lambda:\mathcal{B}\rightarrow[0,\infty]
\]

that assigns to every Borel set $A\in\mathcal{B}$ the amount of point
density contained in $A$.

That is,

\[
A
\longmapsto
\Lambda(A)
\]

is countably additive and satisfies

\[
\Lambda(K)<\infty
\]

for every compact subset
$K\subset\Omega$.
\end{definition}

The Point Density Measure is regarded as the intrinsic mathematical object
describing the spatial distribution of points.
Unlike density functions, it is defined independently of any reference
measure.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Basic Properties}

As a positive locally finite measure,
every Point Density Measure satisfies the following properties.

\begin{proposition}

Let $\Lambda$ be a Point Density Measure.

Then

\begin{enumerate}

\item
$\Lambda(\varnothing)=0$.

\item
If

\[
A\subseteq B,
\]

then

\[
\Lambda(A)\le\Lambda(B).
\]

\item

For every countable collection of pairwise disjoint measurable sets,

\[
\{A_n\}_{n=1}^{\infty},
\]

one has

\[
\Lambda
\left(
\bigcup_{n=1}^{\infty}
A_n
\right)
=
\sum_{n=1}^{\infty}
\Lambda(A_n).
\]

\item

If

\[
K\subset\Omega
\]

is compact,

then

\[
\Lambda(K)<\infty.
\]

\end{enumerate}

\end{proposition}

\begin{proof}

These are the defining properties of a locally finite positive measure.

\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Examples}

The following examples illustrate Point Density Measures.

\paragraph{Example 1. Counting Measure.}

For a finite or countable set $X\subset\Omega$, its counting measure
$\nu(A)=\#(A\cap X)$ is a Borel measure. It is a Point Density Measure
in the above Radon sense only if $X$ is locally finite, meaning that every
compact subset of $\Omega$ meets $X$ in finitely many points. Countability
alone does not suffice: in $\mathbb R$ with its usual topology,
$X=\{1/n:n\ge1\}$ is countable but has infinitely many points in the
compact set $[0,1]$, so its counting measure is not locally finite. (A
finite set is always locally finite.)

\paragraph{Example 2. Empirical Measure.}

For a finite sample

\[
X_N=\{x_1,\ldots,x_N\},
\]

the empirical measure

\[
\widehat{\mu}_N
=
\frac1N
\sum_{i=1}^{N}
\delta_{x_i}
\]

is a normalized Point Density Measure.

\paragraph{Example 3. Intensity Measure.}

For a spatial point process,

the intensity measure

\[
\Lambda(A)
=
\mathbb E[\nu(A)]
\]

is a Point Density Measure whenever it is locally finite.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Point Density Functions}

Point Density Measures are primary mathematical objects.

Density functions arise only relative to a chosen reference measure.

\begin{definition}[Point Density Function]

Let

\[
\Lambda
\]

be a Point Density Measure.

Suppose

\[
\Lambda
\ll
\mu.
\]

Then the Radon--Nikodym theorem guarantees the existence of a measurable
function

\[
\rho
=
\frac{d\Lambda}{d\mu}
\]

satisfying

\[
\Lambda(A)
=
\int_A
\rho(x)
\,d\mu(x)
\]

for every measurable set

\[
A.
\]

The function

\[
\rho
\]

is called the
\emph{Point Density Function}
associated with
\(\Lambda\).

\end{definition}

Consequently,

the Point Density Function is not an intrinsic object;
it depends upon the chosen reference measure.

The Point Density Measure, however,
is independent of coordinates and reference measures and therefore serves
as the primary object of study throughout this paper.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Construction of Point Density Measures}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

In this section we describe how Point Density Measures arise naturally from
discrete point sets through empirical averaging and probabilistic sampling.
This construction distinguishes the intrinsic Point Density Measure from
the underlying counting measure associated with a finite or countable point
configuration.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Counting Measures}

Let $X=\{x_i\}_{i\in I}\subset\Omega$ be a finite or countable
point set. Its associated counting measure is

\[
\nu(A)
=
\#(A\cap X),
\qquad
A\in\mathcal B.
\]

Equivalently,

\[
\nu
=
\sum_{i\in I}
\delta_{x_i}.
\]

The counting measure records the exact number of points contained in each
measurable subset.

If $X$ is locally finite, this counting measure is Radon in the present
proper separable metric setting. In particular, for Lebesgue measure on
$\mathbb R^d$, counting measure on a countable set is singular and has no
Radon--Nikodym density with respect to Lebesgue measure. More generally, a
Radon--Nikodym derivative is asserted only when $\nu\ll\mu$ and both
measures are $\sigma$-finite.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Empirical Measures}

Given

\[
X_N
=
\{x_1,\ldots,x_N\},
\]

the empirical measure is

\[
\widehat{\mu}_N
=
\frac1N
\sum_{i=1}^{N}
\delta_{x_i}.
\]

The empirical measure is a probability measure describing the relative
distribution of the sample.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Construction of the Point Density Measure}

The empirical measure describes relative frequencies. To define a local
averaging construction without undefined ratios, impose the following
hypotheses: $(\Omega,d)$ is a proper separable metric space (closed
bounded sets are compact), $\mathcal B$ is its Borel $\sigma$-algebra,
and $\mu$ is a Radon Borel measure with full support. Fix $r>0$. Properness
and local finiteness imply $0<\mu(B_r(x))<\infty$ for every $x$: the ball
is relatively compact, and full support gives it positive measure. For the
finite empirical probability measure
$\widehat{\mu}_N=N^{-1}\sum_{i=1}^N\delta_{x_i}$, the map
$x\mapsto\widehat{\mu}_N(B_r(x))$ is Borel measurable because each
condition $d(x,x_i)<r$ defines an open set. Thus the ratio below is a
well-defined measurable function.

For every Borel set $A$, define
\[
\rho_r(x)=
\frac{\widehat{\mu}_N(B_r(x))}{\mu(B_r(x))},
\qquad
\Pi_r(A)=\int_A\rho_r(x)\,d\mu(x).
\]
This defines a measure absolutely continuous with respect to $\mu$. It is
locally finite: if $K$ is compact, finitely many balls $B_{r/2}(z_j)$ cover
$K$. For each $x\in K$, some $j$ has $d(x,z_j)<r/2$, so
$B_{r/2}(z_j)\subset B_r(x)$. Therefore $\mu(B_r(x))$ is bounded below
on $K$ by the positive number $\min_j\mu(B_{r/2}(z_j))$. Since the
empirical measure is at most one, $\rho_r$ is bounded on $K$; also
$\mu(K)<\infty$. Hence $\Pi_r(K)<\infty$. The measure $\Pi_r=\rho_r\mu$
is Radon, and its Radon--Nikodym derivative with respect to $\mu$ is
$\rho_r$. These hypotheses ensure both local finiteness and the positive
finite ball measures required by the construction. Without full support a
ball may have zero measure; without properness (or a direct finite-ball
assumption) it may have infinite measure, and the ratio need not be
defined.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Fundamental Properties of Point Density Measures}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

This section establishes the basic structural properties satisfied by
Point Density Measures. These properties follow from the axioms of measure
theory and justify treating Point Density Measures as intrinsic geometric
objects.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Positivity}

\begin{proposition}

Let $\Lambda$ be a Point Density Measure.

Then

\[
\Lambda(A)\ge0
\]

for every measurable set

\[
A\in\mathcal B.
\]

\end{proposition}

\begin{proof}

Since $\Lambda$ is a positive measure,
non-negativity follows directly from the definition of a measure.

\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Monotonicity}

\begin{proposition}

If

\[
A\subseteq B,
\]

then

\[
\Lambda(A)\le\Lambda(B).
\]

\end{proposition}

\begin{proof}

Observe that

\[
B=A\cup(B\setminus A),
\]

where the two sets are disjoint.

Hence,

\[
\Lambda(B)
=
\Lambda(A)
+
\Lambda(B\setminus A)
\ge
\Lambda(A).
\]

\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Finite Additivity}

\begin{proposition}

If

\[
A\cap B=\varnothing,
\]

then

\[
\Lambda(A\cup B)
=
\Lambda(A)+\Lambda(B).
\]

\end{proposition}

\begin{proof}

This follows immediately from the finite additivity of measures.

\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Countable Additivity}

\begin{theorem}

Let

\[
\{A_n\}_{n=1}^{\infty}
\]

be pairwise disjoint measurable sets.

Then

\[
\Lambda
\left(
\bigcup_{n=1}^{\infty}
A_n
\right)
=
\sum_{n=1}^{\infty}
\Lambda(A_n).
\]

\end{theorem}

\begin{proof}

This is precisely the countable additivity axiom satisfied by every
locally finite measure.

\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Continuity from Below}

\begin{theorem}

Suppose

\[
A_1
\subseteq
A_2
\subseteq
\cdots.
\]

Then

\[
\Lambda
\left(
\bigcup_{n=1}^{\infty}
A_n
\right)
=
\lim_{n\rightarrow\infty}
\Lambda(A_n).
\]

\end{theorem}

\begin{proof}

The result follows from the continuity of positive measures.

\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Continuity from Above}

\begin{theorem}

Suppose

\[
A_1
\supseteq
A_2
\supseteq
\cdots
\]

and

\[
\Lambda(A_1)<\infty.
\]

Then

\[
\Lambda
\left(
\bigcap_{n=1}^{\infty}
A_n
\right)
=
\lim_{n\rightarrow\infty}
\Lambda(A_n).
\]

\end{theorem}

\begin{proof}

This is the standard continuity-from-above theorem for finite positive
measures.

\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Absolute Continuity}

The Point Density Measure is an intrinsic measure and therefore exists
independently of any reference measure.

Only under the additional assumption

\[
\Lambda\ll\mu
\]

does the Radon--Nikodym theorem guarantee the existence of a Point Density
Function

\[
\rho
=
\frac{d\Lambda}{d\mu}.
\]

Consequently,

\[
\Lambda(A)
=
\int_A
\rho\,d\mu.
\]

The Point Density Function is therefore a representation of the Point
Density Measure relative to the chosen reference measure.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Summary}

The preceding results demonstrate that Point Density Measures possess all
the structural properties of locally finite positive measures. Their
representation by Point Density Functions is not intrinsic but depends on
the existence of absolute continuity with respect to a prescribed
reference measure. This distinction is fundamental throughout the
remainder of the paper and underlies the applications developed in the
subsequent sections.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Point Density Measures and Geometric Probability}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

The principal objective of this section is to demonstrate how Point
Density Measures naturally generate probability measures on geometric
parameter spaces. This establishes the connection between the abstract
measure-theoretic framework developed in the preceding sections and
applications in geometric probability.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Geometric Parameter Spaces}

Let

\[
(\Omega,\mathcal B)
\]

be a measurable space whose elements represent geometric objects.

Typical examples include

\begin{itemize}

\item points,

\item line segments,

\item curves,

\item chords of a circle,

\item polygons,

\item surfaces,

\item higher-dimensional geometric objects.

\end{itemize}

Suppose

\[
\Lambda
\]

is a Point Density Measure on

\[
(\Omega,\mathcal B).
\]

The quantity

\[
\Lambda(A)
\]

represents the amount of point density assigned to the measurable family
of geometric objects

\[
A\subseteq\Omega.
\]

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Normalization}

If

\[
0<\Lambda(\Omega)<\infty,
\]

then

\[
P(A)
=
\frac{\Lambda(A)}
{\Lambda(\Omega)}
\]

defines a probability measure on

\[
(\Omega,\mathcal B).
\]

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\begin{proposition}

The normalized Point Density Measure

\[
P(A)
=
\frac{\Lambda(A)}
{\Lambda(\Omega)}
\]

is a probability measure.

\end{proposition}

\begin{proof}

Since

\[
\Lambda
\]

is nonnegative,

\[
P(A)\ge0.
\]

Furthermore,

\[
P(\Omega)
=
\frac{\Lambda(\Omega)}
{\Lambda(\Omega)}
=
1.
\]

Finally,

countable additivity follows directly from the countable additivity of

\[
\Lambda.
\]

Hence

\[
P
\]

is a probability measure.

\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Point Density Functions}

Suppose

\[
\Lambda
\ll
\mu,
\]

where

\[
\mu
\]

is a reference measure.

Then

\[
\rho
=
\frac{d\Lambda}{d\mu}
\]

exists.

Consequently,

\[
P(A)
=
\frac{
\displaystyle
\int_A
\rho(x)\,d\mu(x)}
{
\displaystyle
\int_\Omega
\rho(x)\,d\mu(x)
}.
\]

Thus,

probability is obtained by normalizing the Point Density Measure.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Interpretation}

The preceding construction shows that Point Density Measures occupy an
intermediate position between geometric objects and probability theory.

The geometric object determines the measurable parameter space,

the Point Density Measure describes the spatial distribution assigned to
that space,

and normalization produces the corresponding probability measure.

Consequently,

different Point Density Measures defined on the same parameter space
produce different probability measures.

This observation forms the mathematical foundation of the application to
Bertrand's paradox presented in the next section.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Application to Bertrand's Paradox}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

Bertrand's paradox is one of the classical examples in geometric
probability illustrating that the phrase
``choose a geometric object uniformly at random''
is mathematically incomplete unless the underlying probability measure is
specified. The Point Density Measure framework developed in the preceding
sections provides a unified measure-theoretic setting in which the
classical constructions may be interpreted.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{The Parameter Space of Chords}

Let

\[
\Omega
=
\{\text{all chords of a circle}\}
\]

denote the set of all unoriented chords of a circle of radius $R$.

The collection of measurable subsets of

\[
\Omega
\]

forms a measurable space

\[
(\Omega,\mathcal B).
\]

A Point Density Measure

\[
\Lambda
\]

assigns to every measurable family of chords a nonnegative quantity

\[
\Lambda(A),
\qquad
A\in\mathcal B.
\]

Whenever

\[
0<\Lambda(\Omega)<\infty,
\]

the normalized measure

\[
P(A)
=
\frac{\Lambda(A)}
{\Lambda(\Omega)}
\]

defines a probability measure on the parameter space.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Different Sampling Procedures}

The three classical constructions considered by Bertrand correspond to
three different sampling procedures.

Each sampling procedure induces a Point Density Measure

\[
\Lambda_i,
\qquad
i=1,2,3,
\]

defined on the same measurable space of chords.

Normalization therefore produces three probability measures

\[
P_i(A)
=
\frac{\Lambda_i(A)}
{\Lambda_i(\Omega)},
\qquad
i=1,2,3.
\]

Although the measurable space remains unchanged, the Point Density
Measures are different, and consequently the induced probability measures
are generally distinct.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Measure-Theoretic Interpretation}

Suppose

\[
A
\subseteq
\Omega
\]

denotes the family of chords whose lengths exceed the side length of the
inscribed equilateral triangle.

The probability assigned to this event depends upon the Point Density
Measure used to describe the sampling procedure,

\[
P_i(A)
=
\frac{\Lambda_i(A)}
{\Lambda_i(\Omega)}.
\]

Thus the numerical probability is determined jointly by

\begin{enumerate}

\item
the measurable parameter space,

\item
the Point Density Measure,

\item
the induced probability measure.

\end{enumerate}

Consequently,

different sampling procedures naturally produce different probabilities,
even though the underlying geometric object space is identical.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Discussion}

From the perspective of Point Density Measures, the various classical
answers to Bertrand's problem correspond to different normalized measures
defined on the same measurable parameter space.

The apparent paradox therefore arises not from an inconsistency in
probability theory but from comparing probabilities generated by
different Point Density Measures.

The framework developed in this paper emphasizes that a geometric object
space alone does not determine a unique probability distribution.
Additional information specifying the Point Density Measure is required to
construct the associated probability measure.

This interpretation places the classical treatments of Bertrand's paradox
within a common measure-theoretic framework and illustrates how Point
Density Measures provide a natural bridge between geometry and
probability.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Discussion}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

The measure-theoretic formulation developed in this paper separates four
closely related but mathematically distinct objects:

\begin{enumerate}

\item
the counting measure,

\item
the empirical measure,

\item
the point density measure,

\item
the point density function.

\end{enumerate}

Each object serves a different mathematical purpose.

The counting measure records the exact locations of discrete points.

The empirical measure normalizes these counts to produce a probability
measure associated with a finite sample.

The point density measure provides an intrinsic measure-theoretic
description of the spatial distribution of point density.

Whenever absolute continuity with respect to a reference measure holds,
the corresponding point density function is obtained as the
Radon--Nikodym derivative of the point density measure.

This hierarchy clarifies terminology that is frequently used
interchangeably in applications.
In particular, the point density function should be regarded as a
representation of the point density measure rather than as the primary
mathematical object.

The framework also illustrates the relationship between geometry and
probability.
A geometric parameter space alone does not determine a probability
distribution.
A probability measure is obtained only after specifying an appropriate
point density measure and, when finite, normalizing it.
Consequently, different choices of point density measure on the same
geometric parameter space naturally produce different probability
measures.

Although Bertrand's paradox serves as the motivating application in this
paper, the framework is applicable much more broadly.
Possible areas of application include deterministic point clouds,
computational geometry, spatial statistics, stochastic geometry,
sampling theory, image analysis, computer vision, numerical
discretization, and particle-based simulations.
In each of these settings, the point density measure provides a common
measure-theoretic language for describing the spatial distribution of
points independently of any particular coordinate representation.

Finally, the distinction between point density measures and point density
functions emphasizes an important principle of measure theory:
measures are intrinsic geometric objects, whereas density functions
depend upon the choice of reference measure.
This viewpoint places point density within the same conceptual framework
as probability measures, Radon measures, and Hausdorff measures.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Conclusion}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

This paper has presented a unified measure-theoretic framework for point
density measures.
Beginning with counting measures and empirical measures, we introduced
point density measures as intrinsic measure-theoretic objects describing
the spatial distribution of point density.
When absolute continuity with respect to a reference measure holds, the
associated point density function arises naturally through the
Radon--Nikodym theorem.

The framework distinguishes clearly between counting measures, empirical
measures, point density measures, and point density functions, thereby
providing a consistent mathematical language for describing point
distributions.
This distinction clarifies the role of density functions as
representations of measures rather than intrinsic geometric objects.

As an application, Bertrand's paradox was interpreted within this common
measure-theoretic framework.
The analysis shows that different sampling procedures correspond to
different point density measures on a common measurable parameter space,
and consequently induce different probability measures.
Viewed from this perspective, the apparent ambiguity arises from the
choice of measure rather than from any inconsistency in probability
theory.

The framework developed here is intended to provide a common foundation
for the study of point distributions in geometry, probability,
stochastic processes, computational geometry, and related fields.
Future work may investigate additional analytical properties of point
density measures, their approximation from finite data, and their
applications to deterministic and stochastic models.

\bibliographystyle{amsplain}
\bibliography{density_refs2}
\end{document}